\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\hypersetup{pdftitle={Semi-Streaming Approximate Matching Requires Polynomially Many Passes},
  bookmarksnumbered=true}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{fact}[theorem]{Fact}
\crefname{fact}{Fact}{Facts}
\crefname{figure}{Figure}{Figures}

\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Law}{\mathcal{L}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\In}{\mathrm{In}}
\newcommand{\Out}{\mathrm{Out}}
\newcommand{\pin}{\mathrm{in}}
\newcommand{\pout}{\mathrm{out}}
\newcommand{\dg}{\vec{G}}

\definecolor{ink}{HTML}{152F46}
\definecolor{teal}{HTML}{006961}
\definecolor{rust}{HTML}{9D421E}
\definecolor{muted}{HTML}{485F70}
\definecolor{sea}{HTML}{1F5A96}

\title{Semi-Streaming Approximate Matching\\ Requires Polynomially Many Passes}
\date{December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}%
    {\LARGE\@title\par}%
    \vskip 1em%
    {\large\@date\par}%
  \end{center}%
  \vskip .5em}
\makeatother
\author{}

\begin{document}
\maketitle

\begin{abstract}
We show that every randomized semi-streaming algorithm needs
$\Omega(1/\sqrt\eps)$ passes to find a $(1-\eps)$-approximate maximum matching
when the edges arrive in adversarial order. The best previous unconditional
lower bound was $\Omega(\log(1/\eps))$ passes, and the best upper bound is
$O(1/\eps^2)$.

The lower bound already holds for bipartite graphs. It also holds if the
algorithm knows the size of a maximum matching in advance, and if it only has
to output a fractional matching. The proof combines a communication bound,
which follows one random branch of a tree of table lookups, with a graph gadget
that turns the lookups into vertex-disjoint augmenting paths. The results are
formally verified in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the semi-streaming model of Feigenbaum et al.~\cite{FKMSZ05}, the edges of
an $n$-vertex graph $G$ arrive one at a time in an order chosen by an
adversary. An algorithm has $O(n\polylog n)$ bits of memory and may read the
same sequence several times. We ask how many passes it needs to find a
matching of size at least $(1-\eps)\mu(G)$, where $\mu(G)$ is the size of a
maximum matching in $G$ and $0<\eps<1$ is a fixed constant.

McGregor~\cite{McG05} showed that the number of passes can be bounded by a
function of $\eps$ alone. For bipartite graphs, Eggert, Kliemann and
Srivastav~\cite{EKS09} made this function polynomial in $1/\eps$, and the
auction algorithm of Assadi, Liu and Tarjan~\cite{ALT21} brought it down to
$O(1/\eps^2)$; see also the earlier work of Ahn and Guha~\cite{AG13}. Terao~\cite{Ter26} and Chen~\cite{Che26} recently gave the same
bound for general graphs.

Much less was known in the other direction. The first unconditional lower
bound for semi-streaming algorithms that grows with $1/\eps$ is due to Liu, Naidu, Nguyen and
Sundaresan~\cite{LNNS26}; see also Sundaresan's thesis~\cite{Sun26}. They
showed that no $p$-pass semi-streaming algorithm achieves a ratio better than
$1-3^{-p}$ by a constant. A $(1-\eps)$-approximation therefore requires
$\Omega(\log(1/\eps))$ passes. This left open whether
$\polylog(1/\eps)$ passes are enough.

\subsection{Results}

We show that they are not.

\begin{theorem}\label{thm:main}
For every fixed $\eps\in(0,1)$, a randomized semi-streaming algorithm that finds a
$(1-\eps)$-approximate maximum matching with probability at least $2/3$ on every
input needs $\Omega(1/\sqrt\eps)$ passes. This already holds for bipartite
graphs, and for algorithms that output a fractional matching.
\end{theorem}

\Cref{thm:main} follows from a lower bound on the space for each number of
passes.

\begin{theorem}\label{thm:space}
Let $p\ge1$ be an integer and let $0<\eps\le1/(64p^2)$. There is a constant
$c>0$ that depends only on $p$ such that the following holds for infinitely
many $n$. Consider a randomized $p$-pass streaming algorithm that outputs an
integral or fractional matching of size at least $(1-\eps)\mu(G)$ with
probability at least $2/3$, for every $n$-vertex bipartite graph $G$ and every
order of its edges. Then the algorithm uses at least
\[
   n^{\,1+c/(\log\log n)^p}
\]
bits of space.
\end{theorem}

\begin{proof}[Proof of \cref{thm:main} from \cref{thm:space}]
If $\eps>1/64$, then $1/\sqrt\eps<8$, and the theorem only says that at least one
pass is needed. This is clear, since $\eps<1$. So let $\eps\le1/64$, and let $p=\lfloor1/(8\sqrt\eps)\rfloor\ge1$. An
algorithm with fewer than $p$ passes can be viewed as a $p$-pass algorithm that ignores the
remaining passes. By \cref{thm:space}, a $p$-pass algorithm needs
$n^{1+c/(\log\log n)^p}$ bits of space for infinitely many $n$. For large $n$
this is more than $n\log^kn$ for every constant $k$. So a semi-streaming
algorithm needs more than $p$ passes, and $p=\Omega(1/\sqrt\eps)$.
\end{proof}

Our hard graphs have a perfect matching. So $\mu(G)=n/2$ is known, and the
difficulty is only in finding the edges. Estimating $\mu(G)$ is a different
problem, and our proof says nothing about it. We have not tried to optimize the
constants.

\subsection{Overview of the proof}\label{sec:overview}

\paragraph{Table lookups.}
The stream hides a sequence of table lookups. Take $p=2$. There is a secret
index $f_0$, and there are two tables $f_1$ and $f_2$ with random entries. For
each pair of labels $x,y$ we would like to know
\[
   f_2\bigl(xy,\ f_1(x,f_0)\bigr),
\]
where $xy$ is the sequence formed by the two labels. So $f_0$ selects an entry
of $f_1$ for each $x$, and the content of this entry selects which entry of
$f_2$ to read for each $xy$. In every pass the stream presents $f_2$ first,
then $f_1$, and $f_0$ last. During the first pass the algorithm cannot tell
which entries of $f_1$ matter, because it only learns $f_0$ at the end. In the
second pass it can find the right entries of $f_1$, but by then $f_2$ has gone
by again. A third pass would be enough. In general there are $p$ tables, which
can be resolved in $p+1$ passes but not in $p$. We think of the sequences of
labels as the nodes of a tree of depth $p$, in which $xy$ is a child of $x$.

An algorithm could still store some entries of $f_2$ in the hope that they
will be needed, or try to learn something about $f_1$ in the first pass. We
bound all such strategies at once by following one uniformly random branch of
the tree. The index at each node of this branch stays close to uniform given
everything written so far. Its distance from uniform grows only a little at
each level, because a table has many more entries than the algorithm has bits
of memory (\cref{lem:lookup}).

\paragraph{From lookups to matchings.}
We build a graph $G$ with a matching $M$ that is $R$ edges short of perfect
and has exactly $R$ augmenting paths, all vertex-disjoint. Each path
goes down the tree to a leaf and back up, and the edge in the middle of the
path tells us the value at this leaf. Any matching with $|M|+h$ edges reveals at
least $h$ of the paths, and therefore many values. The optimum
$\mu(G)=|M|+R$ will be $O(p^2R)$. So if $\eps$ is a small enough multiple of
$1/p^2$, then a $(1-\eps)$-approximate matching must reveal a constant fraction
of the paths, and the communication bound applies.

\paragraph{Sharing children.}
The edges for a table have to be placed in the graph before we know which of its entries
will be used. A separate copy of the subtree for every possible index would
be far too expensive. Instead, all indices at a node share the same
children. This saves vertices, but now a path could enter a child using
one index and leave it using another, and so report a wrong value.

We prevent this by giving every child label $y$ two \emph{ports} for each
index, an entrance port and an exit port (\cref{fig:graph}). The label $y$ is
a vector, and each index $i$ has a sign vector $\chi_i$. The inner
product $\langle\chi_i,y\rangle$, taken modulo a suitable integer, places $y$ in one
of $8p$ equal bands. If
$y$ is in one of the bands $0$ and $1$, we do not use it for the index $i$.
Otherwise we subtract a multiple of $\chi_i$ from $y$ that moves it to band $0$.
This gives the entrance port. The exit port is obtained in the same way, but with band $1$.
The ports obtained in this way are called \emph{active} for $i$.

Suppose that a path starts and ends at ports that are active for the correct
index, but enters or leaves the child $y$ with a wrong index. Different sign
vectors are almost orthogonal, so moving $y$ along a wrong sign vector hardly changes its
band for the correct index. If the path enters with a wrong index, $y$ must
therefore be in band $0$ for the correct index, and if it leaves with a wrong index, $y$ must be
in band $1$. Both cannot happen at once. If only one of the two indices is wrong, then $y$ is
used for the correct index and is in neither of these bands.

\paragraph{The number of vertices.}
For each index we lose the labels in two of the $8p$ bands, and also those close to the end of a
band. This is an $O(1/p)$ fraction of the children. Over $p$ levels we therefore keep a constant fraction of the
leaves. The price is that a node has about $8p$ entrance ports and $8p$ exit ports
for each of its children. Each of the $p$ levels then has $O(pR)$ vertices, which
gives $O(p^2R)$ in total. In~\cite{LNNS26} every level loses a factor of
about three, which is where the ratio $1-3^{-p}$ comes from.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  port/.style={draw=ink!55,fill=white,rounded corners=2pt},
  act/.style={port,fill=rust!16,draw=rust!70},
  node box/.style={draw=ink!25,fill=ink!4,rounded corners=4pt},
  dot/.style={circle,fill=ink!75,inner sep=1.1pt},
  r/.style={->,rust,line width=.95pt},
  b/.style={->,teal,densely dashed,line width=.95pt},
  lab/.style={font=\small}]
  \foreach \k/\c in {1/2.1,2/0,3/-2.1}{
    \draw[node box] (3.35,\c-.85) rectangle (8.65,\c+.85);
    \foreach \q/\e in {1/.4,2/-.4}{
      \draw[port] (3.6,\c+\e-.31) rectangle (4.2,\c+\e+.31);
      \draw[port] (7.8,\c+\e-.31) rectangle (8.4,\c+\e+.31);
      \foreach \t/\u in {0/.14,1/-.14}{
        \node[dot] (I\k\q\t) at (3.9,\c+\e+\u) {};
        \node[dot] (O\k\q\t) at (8.1,\c+\e+\u) {};
      }
    }
  }
  \foreach \k/\c/\sty in {1/2.1/act,2/0/act,3/-2.1/port}{
    \draw[\sty] (-.3,\c-.38) rectangle (.3,\c+.38);
    \draw[\sty] (11.7,\c-.38) rectangle (12.3,\c+.38);
    \foreach \t/\u in {0/.17,1/-.17}{
      \node[dot] (A\k\t) at (0,\c+\u) {};
      \node[dot] (Z\k\t) at (12,\c+\u) {};
    }
  }
  \foreach \t in {0,1}{
    \draw[r] (A1\t)--(I11\t); \draw[r] (O12\t)--(Z1\t);
    \draw[r] (A2\t)--(I22\t); \draw[r] (I22\t)--(O21\t); \draw[r] (O21\t)--(Z2\t);
    \draw[b] (A2\t)--(I31\t); \draw[b] (I31\t)--(O32\t); \draw[b] (O32\t)--(Z3\t);
  }
  \draw[r] (I110)--(O121); \draw[r] (I111)--(O120);
  \node[lab] at (0,3.35) {root entrances};
  \node[lab] at (12,3.35) {root exits};
  \node[lab] at (3.9,3.35) {entrances};
  \node[lab] at (8.1,3.35) {exits};
  \node[lab,text=muted] at (6,2.67) {child $y_1$};
  \node[lab,text=muted] at (6,.6) {child $y_2$};
  \node[lab,text=muted] at (6,-1.5) {child $y_3$};
  \node[lab,text=muted] at (1.9,-3.3) {arcs of player $1$};
  \node[lab,text=muted] at (6,-3.3) {arcs of player $2$};
  \node[lab,text=muted] at (10.1,-3.3) {arcs of player $1$};
\end{tikzpicture}
\caption{A few arcs of the directed graph for $p=2$. Small boxes are ports. A port of the root has
many vertices, and two of them are shown. The ports of the root that are active for the
correct index $f_0$ are shaded. The solid red paths use $f_0$ at the root and are
complete. In the middle they cross if the bit at the leaf is $1$ (child $y_1$)
and are parallel if it is $0$ (child $y_2$). The dashed green arcs belong to a wrong
index. They start from a port that is also active for $f_0$, which can only
happen if $y_3$ is in band~$0$ for $f_0$. Then a path that enters $y_3$ in this
way cannot leave it through a port that is active for $f_0$.}
\label{fig:graph}
\end{figure}

\paragraph{Relation to earlier work.}
Our proof is closest to the second of the two proofs of Liu et
al.~\cite{LNNS26}, whose graph extends the two-level construction of Konrad and
Naidu~\cite{KN24}. They also use a tree of lookups that arrives in reverse
order, a blackboard protocol, and a gadget based on induced matchings at every
level. In their lookup problem, called Hidden Restrictions, the entries of a
table are indexed by the labels and by all earlier indices on the branch. In
ours they are indexed by the labels and the current index only, so different
indices can share the same children. This is what makes the graph smaller, and
it is also why we need the two ports. For the communication bound, they control
the information about all the relevant entries jointly. It is enough for us to
follow one random branch and to measure the distance from uniform in total
variation.

\section{Related work}\label{sec:related}

\paragraph{Algorithms.}
McGregor's algorithm~\cite{McG05} uses $(1/\eps)^{O(1/\eps)}$ passes on general
graphs. The polynomial bound of~\cite{EKS09} for bipartite graphs was improved in~\cite{EKMS12}.
Ahn and Guha~\cite{AG11,AG13} used linear programming, also for weighted
matching. The auction algorithm of~\cite{ALT21} needs $O(1/\eps^2)$
passes, and this is tight for that algorithm~\cite{KNWW26}. For general
graphs, Fischer, Mitrovi\'c and Uitto~\cite{FMU22} gave the first polynomial
bound, $O(1/\eps^{19})$ passes. It was improved to $O(1/\eps^6)$~\cite{MMSS25},
$O(1/\eps^4)$~\cite{IKY25} and $O(1/\eps^2)$~\cite{Ter26,Che26}. If the
number of passes may depend on $n$, then $O(\log n/\eps)$ passes
suffice~\cite{AG18,Ass25}, and for bipartite graphs there is an algorithm
with $O(\log n\cdot\log(1/\eps)/\eps)$ passes and $O(n)$ words of
space~\cite{AJJST22}. See also~\cite{Tir18,GKMS19,HS23}.

\paragraph{Lower bounds.}
For one pass, Goel, Kapralov and Khanna~\cite{GKK12} ruled out ratios above
$\frac23$ using Ruzsa--Szemer\'edi graphs. After further
progress~\cite{Kap13,Kap21,AJX26a}, Assadi, Jiang and Xiang~\cite{AJX26b} showed
that the ratio $\frac12$ of the greedy algorithm is optimal. For two passes,
Assadi~\cite{Ass22} gave a conditional bound, and Konrad and
Naidu~\cite{KN24} proved unconditionally that the ratio $\frac89$ cannot be beaten by a constant.
For more passes, Assadi and Sundaresan~\cite{AS23} proved an
$\Omega(\log(1/\eps))$ bound under a hypothesis on the density of
Ruzsa--Szemer\'edi graphs. It applies even to estimating $\mu(G)$. Liu et
al.~\cite{LNNS26} removed the hypothesis for the problem of finding a matching.
One of their two proofs uses a framework that was developed for maximal independent
set~\cite{AKNS24}.

Other bounds apply to different ranges of the parameters. Testing for a perfect matching is hard in
a small number of passes~\cite{GO13}. With much less than $n$ space, estimating
$\mu(G)$ is hard as well~\cite{AKSY20}, and with $n^{o(1)}$ space it takes $\Omega(1/\eps)$
passes~\cite{AN21}. Dynamic streams were settled in~\cite{ABKNS25}. The
survey~\cite{Ass23} covers multi-pass lower bounds for graph
problems, including~\cite{CKPSSY21}. The order in which our tables arrive is the one used for pointer
chasing~\cite{NW93}.

\paragraph{Ruzsa--Szemer\'edi graphs.}
These are graphs whose edges decompose into large induced
matchings~\cite{RS78}. Constructions with linear-size matchings are
known~\cite{FLNRRS02,GKK12,AMS12}, as are limits on their number~\cite{FHS17}. Our ports are closely related to the
construction in~\cite{GKK12}, which also divides vectors into bands along many
directions with small pairwise inner products.

\paragraph{Random order.}
If the edges arrive in random order, better ratios are possible in one
pass~\cite{KMM12,FHMRR20,Ber20,AB21,GKMS19,HWK24}. A one-pass $(1-\eps)$-approximation was announced
recently~\cite{FHM26}. For the same $\eps$, our bound shows that adversarial
order requires $\Omega(1/\sqrt\eps)$ passes. Other
separations between the two models are known~\cite{GM09,CCM08}.

\section{Preliminaries}\label{sec:prelims}

\paragraph{Streaming algorithms.}
A \emph{fractional matching} of $G$ assigns a weight of at least $0$ to every edge
such that the weights at each vertex add up to at most $1$. Its size is the sum
of all weights. We call an ordinary matching \emph{integral} when we want to
stress the difference.

A $p$-pass algorithm reads the list of edges of $G$ from beginning to end $p$
times, in the same order each time. It uses $S$ bits of space if its memory
has at most $2^S$ states. After the last pass it outputs an integral or fractional matching that
depends only on its final state. A fractional matching is given as a list of edges with positive weights. A randomized algorithm also has free access to
a random string, both during the passes and when it computes the output. The graph is simple, and only edge insertions occur.

\paragraph{Notation.}
We write $[t]=\{1,\dots,t\}$, and $\log$ denotes the logarithm to base $2$.
For a finite set $\Sigma$, let $\Unif(\Sigma)$ be the uniform distribution on
it. We write $\Law(X)$ for the distribution of a random variable $X$, and
$\Law(X\mid T)$ for its conditional distribution given $T$. This is a random
distribution that depends on the value of $T$. The total variation distance between
distributions $P$ and $P'$ on $\Sigma$ is
\[
   \TV(P,P')=\tfrac12\sum_{x\in\Sigma}|P(x)-P'(x)| .
\]
It is convex in each argument. If $g$ is a function from $\Sigma$ to $[0,1]$, then
the expectations of $g$ under $P$ and $P'$ differ by at most $\TV(P,P')$.

\paragraph{Information.}
We use entropy $H$ and mutual information $I$, both in bits~\cite{CT06}. If $X$
is uniform on $\Sigma$, then
$I(X;T)=\E\,\KL\bigl(\Law(X\mid T)\,\Vert\,\Unif(\Sigma)\bigr)$. Pinsker's inequality then gives
\begin{equation}\label{eq:pinsker}
   \E\,\TV\bigl(\Law(X\mid T),\Unif(\Sigma)\bigr)^2\ \le\ I(X;T).
\end{equation}
If $X=(X_1,X_2,\dots)$ is a finite sequence of independent variables, then
$\sum_{l}I(X_l;T)\le I(X;T)$, because conditional
entropy is subadditive.

\paragraph{Blackboard protocols.}
Players $0,1,\dots,p$ hold independent inputs $f_0,\dots,f_p$. In each
\emph{round} they write one message each on a board that everyone can see, in
the order $p,p-1,\dots,1,0$. A message is a function of the player's input
and the current contents of the board, and its length is fixed in advance. At the end the
output is computed from the board. The \emph{communication cost} $B$ is the
total number of bits written. We use the following standard fact~\cite{RY20}.

\begin{fact}\label{fact:rectangle}
In a deterministic protocol, condition on the contents of the board at any fixed time.
Then the inputs are still independent. Moreover, the conditional distribution
of $f_j$ changes only when player $j$ writes.
\end{fact}
\begin{proof}
Initially every combination of inputs is possible. Once the board so far is fixed, the next
message depends only on the writer's input, so it removes some values of that
input and has no effect on the others. The set of inputs consistent with the
board is therefore always a product of $p+1$ sets, and a message by player $j$ changes only
the set that belongs to $f_j$. Independent inputs remain independent when we
condition on a product set.
\end{proof}

\section{The lookup problem}\label{sec:lookup}

\subsection{Definition}

The problem is described by finite sets of \emph{labels} $Y_1,\dots,Y_p$ and
integers $t_1,\dots,t_p\ge1$. An \emph{address} of length $j$ is a
sequence of labels from
\[
   \cA_j=Y_1\times\dots\times Y_j .
\]
We write $\varnothing$ for the empty address, $\alpha y$ for the address $\alpha$
followed by the label $y$, and $N_j=|\cA_j|$. The addresses form a tree of depth $p$, in
which the children of $\alpha\in\cA_{j-1}$ are the nodes $\alpha y$ with $y\in Y_j$. We say
that the nodes in $\cA_{j-1}$ are at \emph{level} $j$, so the root is at level $1$.
The nodes in $\cA_p$ are the \emph{leaves}.

Each node $\alpha$ of the tree has a hidden \emph{index} $\iota(\alpha)$. For
a node at level $j\le p$ it is an element of $[t_j]$. For a leaf it is a bit in
$\{0,1\}$, and we also call it the \emph{value} of the leaf. The indices are
determined by the players' inputs. Player $0$ holds $f_0\in[t_1]$. For
$1\le j\le p$, player $j$ holds a table $f_j$ that has an entry
$f_j(\alpha,i)$ for every address $\alpha\in\cA_j$ and every
$i\in[t_j]$. The entries of $f_j$ lie in $[t_{j+1}]$ if $j<p$ and in $\{0,1\}$ if
$j=p$. The index of the root is $\iota(\varnothing)=f_0$, and
\begin{equation}\label{eq:lookup}
   \iota(\alpha y)=f_j\bigl(\alpha y,\iota(\alpha)\bigr)
   \qquad\text{for }\alpha\in\cA_{j-1},\ y\in Y_j .
\end{equation}
In words, the index of a node tells us where to look up the indices of its children.
All inputs are independent and uniform. The goal is to
output the values $\iota(w)$ at many leaves $w\in\cA_p$. The protocol can
choose the leaves.

\subsection{The communication bound}

\begin{lemma}\label{lem:lookup}
Consider a deterministic $p$-round protocol with communication cost $B$ whose output is a set of
$k$ distinct leaves together with a claimed value for each of them. If all $k$ values are
correct with probability at least $2/3$ over the random inputs, then
\begin{equation}\label{eq:lookupbound}
   \frac{k}{6N_p}\ \le\ \sum_{j=1}^p\sqrt{\frac{B}{N_jt_j}} .
\end{equation}
\end{lemma}

Note that $N_jt_j$ is the number of entries of $f_j$. The lemma says that if $B$ is much smaller than every
table, then the protocol cannot output a constant fraction of the leaves
correctly.

\begin{proof}
Let $W=(W_1,\dots,W_p)$ be a uniformly random leaf, independent of the inputs
and hence of the board. Write $W_{\le j}$ for its prefix of length $j$. Let
\[
   X_j=\iota(W_{\le j-1}),\qquad 1\le j\le p+1,
\]
be the indices on the branch of $W$. Thus $X_1=f_0$, and
$X_{j+1}=f_j(W_{\le j},X_j)$ by~\eqref{eq:lookup}.

\medskip
\noindent\emph{Predicting one value.}
We use the protocol to predict $X_{p+1}=\iota(W)$. If $W$ is one of the $k$
leaves in the output, predict the claimed value. Otherwise, predict a uniformly
random bit. Since $W$ is independent of the board, it is one of
the $k$ leaves with probability $k/N_p$, independently of whether all the claims are
correct. The prediction is thus correct with probability at least
\[
   \frac{k}{N_p}\cdot\frac23+\Bigl(1-\frac{k}{N_p}\Bigr)\frac12
   \ =\ \frac12+\frac{k}{6N_p}.
\]
On the other hand, if $\iota(W)$ were uniform given $W$ and the final board, every prediction
would be correct with probability exactly $1/2$. Hence the left-hand side
of~\eqref{eq:lookupbound} is at most the expected distance of $\iota(W)$ from
uniform, given $W$ and the final board.

\medskip
\noindent\emph{Following the branch.}
Let $T_j$ be the contents of the board just after player $j$ writes in round $j$, for
$1\le j\le p$, and let $T_{p+1}$ be the final board. Put
\[
   \Delta_j=\E\,\TV\bigl(\Law(X_j\mid T_j,W),\ \Unif\bigr),
\]
where $\Unif$ is the uniform distribution on the possible values of $X_j$. We
have just shown that the left-hand side of~\eqref{eq:lookupbound} is at most
$\Delta_{p+1}$. Also $\Delta_1=0$, because player $0$ has not yet written
anything at time $T_1$. It remains to show that
\begin{equation}\label{eq:step}
   \Delta_{j+1}\ \le\ \Delta_j+\sqrt{\frac{B}{N_jt_j}}
   \qquad\text{for }1\le j\le p .
\end{equation}

The key point is the order of the messages. Player $j$ is
silent between $T_j$ and $T_{j+1}$. For $j<p$, its next message is in round
$j+1$, after the message of player $j+1$. For $j=p$, it has already written its
last message. By
\cref{fact:rectangle}, the distribution of $f_j$ given the board is the same at both times. Moreover, given $T_{j+1}$ and
$W$, the table $f_j$ is independent of $X_j$, which is determined by $W$ and
$f_0,\dots,f_{j-1}$.

For an entry $(\alpha,i)$ of $f_j$, let
\[
   \tau_{\alpha,i}=\TV\bigl(\Law(f_j(\alpha,i)\mid T_j),\ \Unif\bigr)
\]
be its distance from uniform at time $T_j$. This is a random variable
that depends only on $T_j$. Given $T_{j+1}$ and $W$, the index
$X_{j+1}$ is the entry of $f_j$ at $(W_{\le j},X_j)$. Its distribution is therefore a mixture of
the distributions of the entries $(W_{\le j},i)$ at time $T_j$, with weights
$\Pr[X_j=i\mid T_{j+1},W]$. By convexity of total variation distance,
\[
   \Delta_{j+1}\ \le\ \E\,\tau_{W_{\le j},X_j} .
\]

Now condition only on $T_j$ and $W$, and replace $X_j$ by a uniformly random
index. The numbers $\tau_{\alpha,i}$ lie in $[0,1]$, so this changes the
expectation by at most $\Delta_j$. Since $W_{\le j}$ is uniform on $\cA_j$ and
independent of $T_j$, after the replacement we are looking at a uniformly
random entry of the table:
\[
   \Delta_{j+1}\ \le\ \Delta_j+\frac1{N_jt_j}\sum_{\alpha,i}\E\,\tau_{\alpha,i}
   \ \le\ \Delta_j+\Bigl(\frac1{N_jt_j}\sum_{\alpha,i}\E\,\tau_{\alpha,i}^2\Bigr)^{1/2}.
\]
The second step is the Cauchy--Schwarz inequality. The entries of $f_j$ are independent and uniform, so
\eqref{eq:pinsker} and the subadditivity noted below it give
\[
   \sum_{\alpha,i}\E\,\tau_{\alpha,i}^2\ \le\ \sum_{\alpha,i}I\bigl(f_j(\alpha,i);T_j\bigr)
   \ \le\ I(f_j;T_j)\ \le\ H(T_j)\ \le\ B .
\]
This proves~\eqref{eq:step}. Summing over $j$ completes the proof.
\end{proof}

\section{Ports}\label{sec:ports}

We now define the labels and the ports for one level of the tree. A path in our
graph will enter a child $y$ through an entrance port and leave it through an
exit port. Both ports depend on an index $i$. All indices share the same
children and the same ports, and we need to make sure that a path cannot mix
two indices.

Let $d$ be a multiple of $8p$. The labels are the vectors
\[
   Y=(\Z_{8pd})^d ,
\]
where $\Z_{8pd}$ denotes the integers modulo $8pd$.
Let $\chi_1,\dots,\chi_t\in\{-1,1\}^d$ be sign vectors that are nearly
orthogonal, in the sense that
\begin{equation}\label{eq:orth}
   |\langle\chi_i,\chi_{i'}\rangle|<\frac{d}{64p^2}\qquad\text{for all }i\ne i'.
\end{equation}

\paragraph{Bands.}
The \emph{score} of $y\in Y$ for the index $i$ is
\[
   \ell_i(y)=\langle\chi_i,y\rangle \bmod 8pd\ \in\{0,\dots,8pd-1\}.
\]
Divide the possible scores into $8p$ \emph{bands} of length $d$, so that band
$b$ is the interval $[bd,(b+1)d)$ for $0\le b<8p$. The \emph{middle} of a band
is what remains after we remove an interval of length $\frac{d}{8p}$ at each of
its two ends. A label $y$ is \emph{active} for $i$ if $\ell_i(y)$ lies in the
middle of a band $b\ge2$. We then write $b_i(y)=b$, and denote the set of active
labels by $D_i\subseteq Y$.

\paragraph{Ports.}
A \emph{port} is a pair $(b,v)$ with $2\le b<8p$ and $v\in Y$. The entrance port
and the exit port of $y\in D_i$ for the index $i$ are
\begin{equation}\label{eq:ports}
   \pin_i(y)=\bigl(b,\ y-b\chi_i\bigr),\qquad
   \pout_i(y)=\bigl(b,\ y-(b-1)\chi_i\bigr),\qquad\text{where }b=b_i(y).
\end{equation}
Since $\langle\chi_i,\chi_i\rangle=d$, subtracting $\chi_i$ from a vector lowers
its score for $i$ by exactly $d$ and moves it down by one band. So the vector in
$\pin_i(y)$ has its score in the middle of band $0$, and the vector in
$\pout_i(y)$ has its score in the middle of band $1$ (\cref{fig:bands}). The
ports $\pin_i(y)$ with $y\in D_i$ are the \emph{active entrance ports} for $i$,
and the ports $\pout_i(y)$ with $y\in D_i$ are the \emph{active exit ports} for
$i$.

The same port may be active for several indices and belong to a different label
for each of them. Saying that $\pin_{i'}(y)$ is an active entrance port for $i$
means that it equals $\pin_i(y')$ for some $y'\in D_i$, and $y'$ need not be
$y$. Part~\ref{P:check} of the next lemma is the property that prevents a path
from mixing indices.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.8cm,y=1cm,>=Stealth]
  \foreach \h in {0,...,7}{
    \fill[black!6] (\h+.015,0) rectangle (\h+.985,.6);
    \node[font=\small,text=muted] at (\h+.5,-.28) {band $\h$};
  }
  \fill[sea!20] (.125,0) rectangle (.875,.6);
  \fill[rust!20] (1.125,0) rectangle (1.875,.6);
  \foreach \h in {2,...,7}{\fill[teal!22] (\h+.125,0) rectangle (\h+.875,.6);}
  \node[font=\footnotesize,text=sea] at (.5,.3) {entrance};
  \node[font=\footnotesize,text=rust] at (1.5,.3) {exit};
  \node[text=teal] at (5.5,.3) {$y$};
  \draw[->,sea,thick] (5.57,.68) to[out=142,in=34] node[pos=.5,above,font=\small] {$y-5\chi_i$} (.5,.68);
  \draw[->,rust,thick] (5.43,.68) to[out=155,in=25] node[pos=.5,below,font=\small] {$y-4\chi_i$} (1.5,.68);
\end{tikzpicture}
\caption{Scores for the index $i$ when $p=1$. The middle of each band is
colored. Active labels have their scores in the middle of bands $2$ to $7$. A
label $y$ in band $5$ moves to band $0$ for its entrance port and to band $1$ for its exit
port.}
\label{fig:bands}
\end{figure}

\begin{lemma}\label{lem:ports}
The following hold for every $i\in[t]$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
\item\label{P:count} $|D_i|=\bigl(1-\frac1{4p}\bigr)^2|Y|$.
\item\label{P:inj} The maps $\pin_i$ and $\pout_i$ are injective on $D_i$.
\item\label{P:name} If $y\in D_i$, then $y$ and either of the two ports $\pin_i(y)$ and $\pout_i(y)$
determine $i$. The two ports together determine both $i$ and $y$.
\item\label{P:check} Let $y$ be active for both $i'$ and $i''$. If $\pin_{i'}(y)$
is an active entrance port for $i$ and $\pout_{i''}(y)$ is an active exit port
for $i$, then $i'=i''=i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{P:count} Fix all coordinates of $y$ except the first. As the first
coordinate runs over $\Z_{8pd}$, the score $\ell_i(y)$ takes every value exactly
once. A fraction $1-\frac2{8p}$ of the scores lies in a band $b\ge2$, and the
same fraction of each band is in its middle.

\ref{P:inj} A port records $b$, and for fixed $b$ the map is a translation.

\ref{P:name} The sign vectors are distinct by~\eqref{eq:orth}. From $y$ and a
port we know $c\chi_i$ modulo $8pd$, where $c\in\{b,b-1\}$ is known. Since
$1\le c<8p$ and $d\ge2$, the residues $c$ and $-c$ are different, so we can read
off $\chi_i$. The difference of the vectors in the two ports is $\chi_i$, and
$y$ is then determined by $\pin_i(y)$.

\ref{P:check} We first show that
\begin{align}
   &\text{if }i'\ne i,\text{ then }\ell_i(y)\text{ lies in band }0,\label{eq:band0}\\
   &\text{if }i''\ne i,\text{ then }\ell_i(y)\text{ lies in band }1.\label{eq:band1}
\end{align}
Suppose that $i'\ne i$, and let $b=b_{i'}(y)$. Since $\pin_{i'}(y)$ is an active
entrance port for $i$, the score of its vector $y-b\chi_{i'}$ for $i$ is in the
middle of band $0$. To get back to $y$ we add $b\chi_{i'}$, which changes the
score for $i$ by $b\langle\chi_i,\chi_{i'}\rangle$. By~\eqref{eq:orth} and
$b<8p$, this is less than $\frac{d}{8p}$ in absolute value. Such a change cannot
move a score from the middle of a band to another band, which
proves~\eqref{eq:band0}. The proof of~\eqref{eq:band1} is the same, with $b-1$
and band $1$ in place of $b$ and band $0$.

The score $\ell_i(y)$ cannot be in both bands, so $i'$ and $i''$ are not both
different from $i$. If exactly one of them equals $i$, then $y$ is active for
$i$, and $\ell_i(y)$ lies in a band $b\ge2$. This contradicts whichever
of~\eqref{eq:band0} and~\eqref{eq:band1} applies to the other one.
\end{proof}

There are exponentially many sign vectors that satisfy~\eqref{eq:orth}.

\begin{lemma}\label{lem:signs}
There is a constant $\beta\in(0,1)$ that depends only on $p$ such that for all
sufficiently large $d$ there are $t\ge2^{\beta d}$ vectors in $\{-1,1\}^d$ that
satisfy~\eqref{eq:orth}.
\end{lemma}
\begin{proof}
Let $\beta=2^{-14}p^{-4}$, and choose $t=\lfloor e^{\beta d}\rfloor$ vectors
independently and uniformly at random. This is at least $2^{\beta d}$ when $d$
is large. By Hoeffding's inequality, a given pair violates~\eqref{eq:orth} with
probability at most $2e^{-(d/64p^2)^2/(2d)}=2e^{-2\beta d}$. There are fewer than
$t^2/2$ pairs, so with positive probability no pair violates~\eqref{eq:orth}.
\end{proof}

\section{The graph}\label{sec:graph}

We now turn the lookup problem into a matching problem. For each level
$j\in[p]$ we use the construction of \cref{sec:ports} with a dimension $d_j$ to
be chosen later. We denote the resulting labels by $Y_j$, the set of ports by
$\cP_j$, the number of sign vectors by $t_j$, and the number of active labels
for an index by $a_j$. By \cref{lem:ports}\ref{P:count}, $a_j$ does not depend
on the index. Whether a label is active depends on the level and the index, but
we omit the level from the notation $D_i$, $\pin_i$ and $\pout_i$.

Let $K_{p+1}=2$ and $K_j=a_jK_{j+1}$ for $1\le j\le p$. Put $R=K_1$. \Cref{lem:paths}
will show that $K_j$ is the number of paths through a node at level $j$ for any
fixed index.

\subsection{The directed graph}

The vertices of the directed graph $\dg$ depend only on the parameters. For each level $j\in[p]$ and each
$\alpha\in\cA_{j-1}$, there are two arrays of vertices, the \emph{entrances}
$\In_\alpha$ and the \emph{exits} $\Out_\alpha$. Each is a copy of
$\cP_j\times[K_{j+1}]$. That is, every port is expanded into a
block of $K_{j+1}$ vertices, and the vertices in a block have \emph{positions} $u\in[K_{j+1}]$. At the last
level the two positions are $0$ and $1$.

Call an entrance $(\pi,u)$ \emph{active} for $i\in[t_j]$ if $\pi$ is an active entrance
port for $i$, and similarly for exits. By \cref{lem:ports}\ref{P:inj}, each of the two arrays at level $j$ has
$a_jK_{j+1}=K_j$ active vertices for $i$. We fix a numbering of them by
$[K_j]$.

The arcs depend on the tables. Player $j$ generates the following arcs for each entry $(\alpha y,i)$ of
$f_j$, where $\alpha\in\cA_{j-1}$, $y\in Y_j$ and $y$ is active for $i$. Let $g=f_j(\alpha y,i)$
be the content of the entry. Entries for which $y$ is not active generate no arcs.
\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
\item If $j<p$, then $g$ is an index for the child $\alpha y$. For each
$u\in[K_{j+1}]$ there is an arc from the entrance $(\pin_i(y),u)$ of $\alpha$ to the
$u$th active entrance of $\alpha y$ for $g$, and an arc from the
$u$th active exit of $\alpha y$ for $g$ to the exit $(\pout_i(y),u)$ of $\alpha$.
\item If $j=p$, then $g$ is a bit. For each $u\in\{0,1\}$ there is an arc from the entrance
$(\pin_i(y),u)$ of $\alpha$ to the exit $(\pout_i(y),u\oplus g)$ of $\alpha$, where $\oplus$ is addition modulo $2$.
\end{itemize}
Thus the two arcs of an entry of the last table are parallel if its bit is $0$,
and they cross if its bit is $1$.

By \cref{lem:ports}\ref{P:name}, the two endpoints of an arc determine the entry
that generates it. For $j<p$ the endpoints show $\alpha$, $y$ and one of the ports
$\pin_i(y)$ and $\pout_i(y)$, and for $j=p$ they show $\alpha$ and both ports. In
particular, no two entries generate the same arc.

\begin{lemma}\label{lem:paths}
Let $\alpha\in\cA_{j-1}$ and $i\in[t_j]$. There are exactly $K_j$ directed paths in
$\dg$ from an active entrance of $\alpha$ for $i$ to an active exit of $\alpha$ for $i$. They are vertex-disjoint, and every active entrance and
every active exit of $\alpha$ for $i$ is on one of them.

Suppose moreover that $i=\iota(\alpha)$. Then each of these paths contains exactly one arc of player $p$. The entry that generates this arc
has the form $(w,\iota(w'))$, where $w$ is a leaf below $\alpha$ and $w'$ is its parent, so its content is $\iota(w)$. For each leaf $w$,
either two of the paths or none of them use an entry at~$w$.
\end{lemma}

\begin{proof}
We use induction on $j$, from $j=p$ down to $1$. Let first $j=p$. A path from $\In_\alpha$ to $\Out_\alpha$ is a single arc. It is generated by one
entry $(\alpha y,i')$, and goes from port $\pin_{i'}(y)$ to port $\pout_{i'}(y)$. If both of these
ports are active for $i$, then $i'=i$ by \cref{lem:ports}\ref{P:check}. The paths are thus exactly the arcs of the
entries $(\alpha y,i)$ with $y\in D_i$. For each such $y$ they
match the two positions of $\pin_i(y)$ with those of $\pout_i(y)$. This proves both parts.

Now let $j<p$. The only arcs that leave an exit of a child $\alpha y$ lead to
exits of $\alpha$. So a path that enters the child $\alpha y$ stays in its
subtree until it returns to $\alpha$ through an exit of $\alpha y$. Hence a path from
$\In_\alpha$ to $\Out_\alpha$ enters and leaves the same child.

Consider a path between active vertices for $i$. Suppose
that it enters the child $\alpha y$ by an arc of the entry $(\alpha y,i')$ and leaves it by an arc
of the entry $(\alpha y,i'')$. Then $\pin_{i'}(y)$ and $\pout_{i''}(y)$ are active for $i$,
so \cref{lem:ports}\ref{P:check} gives $i'=i''=i$. Both arcs belong to the same entry, and the part of the path inside
the child runs from an active entrance to an active exit of $\alpha y$ for the index $f_j(\alpha y,i)$.

By induction there are exactly $K_{j+1}$ such paths inside the child, they are disjoint, and they
cover all active entrances and exits of the child for this index. The arcs of the entry $(\alpha y,i)$ extend them to
$K_{j+1}$ disjoint paths that cover the blocks of $\pin_i(y)$ and $\pout_i(y)$. Different labels $y\in D_i$ have
different children and, by \cref{lem:ports}\ref{P:inj}, different ports. Altogether there are
$a_jK_{j+1}=K_j$ disjoint paths that cover the active vertices. If $i=\iota(\alpha)$, then
$f_j(\alpha y,i)=\iota(\alpha y)$ by~\eqref{eq:lookup}, and the second part follows by induction.
\end{proof}

We apply the lemma to the root. There are $R=K_1$ disjoint paths from the entrances of the root to
its exits that are active for $f_0$. We call them the \emph{complete paths}.

\subsection{The bipartite graph}

We obtain a bipartite graph $G$ from $\dg$ by the usual vertex splitting. Replace every vertex $v$
outside the two arrays of the root by a left copy $v_L$ and a right copy $v_R$, joined by an edge. Each
entrance of the root has only a left copy, and each exit of the root has only a right copy. An arc from $v$ to $v'$ becomes the
edge $v_Lv'_R$.

Finally, attach a \emph{pendant vertex}, that is, a new vertex of degree one, to every entrance and every exit of the root
that is not active for $f_0$. Let $M$ be the matching that consists of all the edges
$v_Lv_R$ and all the edges to pendant vertices. The unmatched vertices are
the $R$ active entrances on the left and the $R$ active exits on the right. The edges $v_Lv_R$ are the same for all inputs. The edges to pendant vertices
depend only on $f_0$, and we assign them to player $0$.

\begin{lemma}\label{lem:graph}
The graph $G$ has a perfect matching, and $|M|=\mu(G)-R$. Given $f_0$ and any matching $Q$
in $G$, one can compute at least $(|Q|-|M|)/2$ distinct leaves $w\in\cA_p$ together with the correct values $\iota(w)$.
\end{lemma}

\begin{proof}
An $M$-augmenting path, followed from its left endpoint, starts at an active entrance of the root. It
alternates between edges $v_Lv'_R$ that come from arcs and edges of $M$. Whenever it reaches a right copy
$v'_R$ with a left copy $v'_L$, it continues to $v'_L$, and at an active exit of the root it ends. It cannot visit an inactive exit of the root, because the only
way to continue from there leads to a pendant vertex. Hence the $M$-augmenting paths
correspond exactly to the complete paths in $\dg$. There are $R$ of them, they are disjoint, and they cover all the unmatched vertices. Augmenting along
all of them gives a perfect matching.

Now consider a matching $Q$ and the symmetric difference of $M$ and $Q$. Its components are paths and
cycles on which the edges of $M$ and $Q$ alternate. Only an $M$-augmenting path has more edges from $Q$ than from $M$, and
then only one more. So at least $|Q|-|M|$ components are $M$-augmenting
paths. Since $f_0$ determines $M$, we can find them. By \cref{lem:paths}, each of them contains exactly
one edge that comes from an arc of player $p$. This arc shows a leaf $w$, and $\iota(w)$ is $0$ if
its endpoints have the same position and $1$ otherwise. At most two of the paths give the same leaf.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

\subsection{The size of the graph}

\begin{lemma}\label{lem:size}
We have $N_p\le R\le2N_p$, and $\mu(G)\le32p^2R$.
\end{lemma}

\begin{proof}
By \cref{lem:ports}\ref{P:count} and Bernoulli's inequality,
\begin{equation}\label{eq:survive}
   \prod_{j=1}^p\frac{a_j}{|Y_j|}\ =\ \Bigl(1-\frac1{4p}\Bigr)^{2p}\ \ge\ \frac12 .
\end{equation}
Since $N_p=|Y_1|\cdots|Y_p|$ and $R=2a_1\cdots a_p$, this gives the first
statement.

Consider level $j$. There are $N_{j-1}$ nodes at this level, and each has two
arrays of size $|\cP_j|K_{j+1}\le8p\,|Y_j|\,K_{j+1}$. So the level has at most
$16p\,N_jK_{j+1}$ vertices. Since $R=a_1\cdots a_jK_{j+1}$, \eqref{eq:survive}
also shows that $N_jK_{j+1}\le2R$. Thus $\dg$ has at most $32p^2R$ vertices.

Every edge of $M$ either joins the two copies of a vertex of $\dg$ outside the
root arrays, or contains an inactive vertex of one of the root arrays. The $2R$
active vertices of the root arrays are not matched by $M$. So
$|M|\le32p^2R-2R$, and $\mu(G)=|M|+R\le32p^2R$.
\end{proof}

\subsection{Choosing the dimensions}

\Cref{lem:lookup} is useful if every table has many more entries than there are
leaves. The number of leaves below a child of a node at level $j$ is
$N_p/N_j=|Y_{j+1}|\cdots|Y_p|$, so we want $t_j$ to be much larger than this
number. Here $\log t_j$ is proportional to $d_j$, and $\log|Y_j|$ is larger than
$d_j$ only by a logarithmic factor. So it suffices that the dimensions shrink by
a somewhat larger factor from each level to the next.

Let $m$ be a large multiple of $8p$, and let $\beta$ be the constant in
\cref{lem:signs}. We choose
\[
   d_j=m\,r^{p-j},\qquad\text{where } r=\Bigl\lceil\frac8\beta\log m\Bigr\rceil ,
\]
and $t_j\ge2^{\beta d_j}$. For large $m$ we have $8pd_j\le m^2$ for all $j$, and therefore
\begin{equation}\label{eq:labels}
   \log|Y_j|=d_j\log(8pd_j)\le2d_j\log m .
\end{equation}
The sum of the dimensions after level $j$ is at most $2d_j/r$. Hence
\[
   \log\frac{N_p}{N_j}\ \le\ 2\log m\sum_{l>j}d_l\ \le\ \frac{4d_j\log m}{r}
   \ \le\ \frac{\beta d_j}{2},
\]
and since $d_j\ge m$,
\begin{equation}\label{eq:cells}
   N_jt_j\ \ge\ N_p\,2^{\beta d_j/2}\ \ge\ N_p\,2^{\beta m/2}
   \qquad\text{for }1\le j\le p .
\end{equation}

Let $n=2\mu(G)$ be the number of vertices of $G$. By \cref{lem:size},
$2N_p\le n\le128p^2N_p$. In particular, $n$ tends to infinity with $m$. We express
$m$ in terms of $n$. On the one hand, $n\ge|Y_p|\ge2^m$, so $\log m\le\log\log n$. On the other
hand, \eqref{eq:labels} gives $\log N_p\le4d_1\log m=O(m\log^pm)$, where the
constant depends only on $p$. Therefore
\begin{equation}\label{eq:m}
   m\ =\ \Omega\Bigl(\frac{\log n}{(\log\log n)^p}\Bigr) .
\end{equation}

\subsection{From streaming to communication}

\begin{proof}[Proof of \cref{thm:space}]
Suppose that an algorithm as in the theorem uses $S$ bits of space. Choose the
inputs $f_0,\dots,f_p$ uniformly at random. The stream consists of the edges
generated by player $p$, then those of player $p-1$, and so on, ending with
those of player $0$. The edges $v_Lv_R$ do not depend on the inputs, and we put them at the
beginning, in the block of player $p$. Within a block we use a fixed order of
the table entries.

The algorithm succeeds with probability at least $2/3$ on every graph. So we can
fix its random string in such a way that it succeeds with probability at least
$2/3$ over the random inputs.

The players simulate this deterministic algorithm. Each player runs it on its
own block, starting from the memory state that the previous player wrote on the
board, and then writes the new state. One pass corresponds to one round. After
the last round, player $0$ also writes $f_0$. This takes at most $\lceil\log n\rceil$ bits,
since there are only $2^{d_1}$ sign vectors, and so $t_1\le2^{d_1}\le|Y_1|\le n$. The communication cost is
\[
   B\ \le\ p(p+1)S+\lceil\log n\rceil .
\]

The final board determines the output of the algorithm and the index $f_0$.
Suppose that the algorithm succeeds. Let $G'$ be the graph formed by the edges in its output, or by those of
positive weight if the output is fractional. In a bipartite graph, the maximum
size of a fractional matching is equal to the maximum size of an integral
matching~\cite[Chapter~18]{Sch03}. So $G'$, which is a subgraph of $G$, contains
an integral matching $Q$ that is at least as large as the output, and
$|Q|\ge(1-\eps)\mu(G)$. Since $\eps\le1/(64p^2)$ and $\mu(G)\le32p^2R$,
\[
   |Q|-|M|\ \ge\ (1-\eps)\mu(G)-\bigl(\mu(G)-R\bigr)\ =\ R-\eps\mu(G)\ \ge\ \frac R2 .
\]
By \cref{lem:graph}, the correct values of $k=\lceil R/4\rceil$ distinct leaves
can be computed from the board. If this computation does not give $k$ leaves,
which only happens when the algorithm fails, the protocol outputs arbitrary
values for $k$ arbitrary leaves. We have $k\ge N_p/4$, so \cref{lem:lookup}
and~\eqref{eq:cells} give
\[
   \frac1{24}\ \le\ \frac{k}{6N_p}\ \le\ \sum_{j=1}^p\sqrt{\frac{B}{N_jt_j}}
   \ \le\ p\,\sqrt{\frac{B}{N_p\,2^{\beta m/2}}} .
\]
Since $N_p=\Omega(n)$, it follows that $B=\Omega(n\,2^{\beta m/2})$, where the constant
depends only on $p$. Together with the upper bound on $B$ and with~\eqref{eq:m}, this gives
$S\ge n\cdot2^{c\log n/(\log\log n)^p}=n^{1+c/(\log\log n)^p}$ for a suitable constant $c>0$ and
all large $m$. Every large multiple $m$ of $8p$ gives such an $n$, so there are
infinitely many of them.
\end{proof}

\section{Open problems}\label{sec:open}

The number of passes needed for a $(1-\eps)$-approximation is now known to be
between $\Omega(\eps^{-1/2})$ and $O(\eps^{-2})$. We do not know which exponent
is right. In our construction each of the $p$ levels has $\Theta(pR)$ vertices.
Improving the exponent with this approach would require levels with $o(pR)$
vertices.

Our bound is about finding a matching. Is there also an unconditional lower
bound on the number of passes that is polynomial in $1/\eps$ for estimating
$\mu(G)$ up to a factor of $1\pm\eps$ in semi-streaming space?

\section*{AI use}\addcontentsline{toc}{section}{AI use}
GPT-6.3 Astra (OpenAI) solved this problem completely and without supervision,
including the construction and the proof. Claude (Anthropic) was used to
polish the paper and the writing.

A Lean~4 formalization of \cref{thm:main,thm:space} is available in the
\href{https://github.com/farhadi94/sqrt-pass-matching-lower-bound}{accompanying repository}. It
depends only on the standard axioms of Lean. The formal version is more general
than the paper. It covers all sufficiently large $n$ and any constant success probability, and it
gives a better constant.

\begingroup
\small
\raggedright
\let\origbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \origbibliography{#1}%
  \interlinepenalty=10000
  \setlength{\itemsep}{2.5pt}%
  \setlength{\parskip}{0pt}%
}
\bibliographystyle{alphaurl}
\bibliography{refs}
\endgroup

\end{document}